\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,top=.98in,bottom=.96in,headheight=23pt,headsep=15pt,footskip=25pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage{microtype,graphicx,booktabs,enumitem,xcolor,titlesec,fancyhdr,caption}
\definecolor{ink}{HTML}{143A4C}
\definecolor{wave}{HTML}{066662}
\definecolor{rust}{HTML}{A34128}
\definecolor{dim}{HTML}{4D616B}
\usepackage[colorlinks=true,linkcolor=wave,citecolor=wave,urlcolor=wave,bookmarksnumbered=true]{hyperref}
\setlist{itemsep=2pt,topsep=3pt,leftmargin=2.2em}
\setlist[enumerate]{label=\textup{(\roman*)}}
\titleformat{\section}{\Large\bfseries\color{ink}}{\textcolor{rust}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{12pt plus 2pt}{5pt}
\newtheoremstyle{tidy}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{tidy}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathsf T}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\lead}[1]{\par\noindent{\bfseries\color{ink}#1.}\enspace}
\DeclareCaptionLabelSeparator{gap}{.\enspace}
\renewcommand{\headrulewidth}{.35pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{wave}\leaders\hrule height \headrulewidth\hfill}}
\fancypagestyle{first}{\fancyhf{}\renewcommand{\headrulewidth}{0pt}\fancyfoot[R]{\small\color{dim}\thepage}}
\newcommand{\front}[2]{%
\thispagestyle{first}
\noindent{\sffamily\footnotesize\bfseries\color{wave}LEARNED RESPONSE LABS}\par
\vspace{6pt}\noindent{\color{ink}\fontsize{23.2}{28}\selectfont\bfseries #1\par}
\vspace{3pt}\noindent{\color{ink}\large #2\par}
\vspace{6pt}\noindent{\large Adam Guetz}\hfill{\small\sffamily\color{dim}\releasedate}\par
\vspace{3pt}\noindent{\color{wave}\rule{\linewidth}{.65pt}}\par\vspace{4pt}}

\pdftrailerid{}
\newcommand{\shorttitle}{How many folds connect the disks?}
\newcommand{\releasedate}{1 January 2027}
\newcommand{\one}{\mathbf 1}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\To}{T_{\ord}}

\newcommand{\bP}{\mathbb P}

\newcommand{\data}[1]{{\small\ttfamily #1}}
\newenvironment{picturebox}{\par\medskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\medskip}
\newcommand{\topic}[1]{\par\medskip\noindent{\sffamily\small\bfseries\color{wave}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\hypersetup{pdftitle={How many folds connect the disks?},pdfauthor={Adam Guetz},
pdfsubject={A sharp count for a straight interval of positive targets}}
\newcommand{\D}{D_n}

\newcommand{\minus}{\mathord{-}}
\newcommand{\Disc}{\operatorname{disc}}

\newcommand{\JJ}{\mathcal J}

\makeatletter\@addtoreset{equation}{section}\makeatother
\begin{document}
\pdfbookmark[1]{How many folds connect the disks?}{paper.front}
\front{How many folds connect the disks?}{A sharp count on a straight line of positive targets}
\noindent
Start at the center of the graph below. There are four real solutions
of the degree-two scattering equations. Walk to the right. Two meet,
disappear from the real plot and reappear. Walk to the left from
the center. A different pair does the same thing. The pairs share
one member, the solution at infinity. The ordered disk stays apart.

\begin{picturebox}
\includegraphics[width=\linewidth]{quartic.pdf}
\captionof{figure}{\textbf{Four turns suffice.}
The target moves on a straight segment with six fixed external rows.
The top plot shows the ordered root $x$. The bottom shows $1/x$ for
the other roots, so the central point marked infinity is regular.
In each shaded band one of the other three disks remains real.
The curves are numerical, with the labels and root counts derived
in Section~\ref{sec:six}.}
\label{fig:quartic}
\end{picturebox}

\topic{One line at every size}
For $m=4$, $k=1$ and $n\ge6$ there are generically
$\D=2^{n-3}-n+2$ disks. Fix a positive flag and require all disks
to be real at both ends of a strict interior segment. If the ordinary
folds along the segment connect all but the ordered disk, there must
be at least $2(\D-2)$ of them. For each $n$ a nonempty open set of
flags and segments attains this bound. Loops arbitrarily close to the
segment generate the full symmetric group on the other disks. For
$n=7$ a matrix with small integer entries shows all eighteen folds
(Figure~\ref{fig:seven}).

At this minimum the moving sheets have a real rational model of
degree $\D-1$ near the segment. Its construction explains why the
four turns above also occur in a single cubic.
\clearpage
\section{The experiment and the lower bound}\label{sec:question}

Let $Z=(f,z)$ be an $n$-by-five matrix. The first column is positive,
and every increasing maximal minor of the first three columns and
of all five columns is positive. Call these data a positive flag.
The target $Y=(1,y)$ is \emph{strict} if $y$ belongs to the open
interior of the convex hull of $z_i/f_i$ in $\R^4$. Equivalently all
rows can participate with strictly positive coefficients in a
representation of $Y$. The flag stays fixed as the target moves.

\subsection{What is a disk?}

Write $z-fy=(\lambda,\mu)$ in two pairs of columns. Set
$[ij]=\det(\lambda_i,\lambda_j)$ and $e_i=[i,i+1]$ cyclically.
The first two entries of $y$ lie in the interior of the strictly
convex projected polygon. Thus the directions of $\lambda_i$ make
one positive turn, with all successive gaps between $0$ and $\pi$.
Define a symmetric matrix by
\begin{equation}\label{eq:q}
 (Qu)_i=\frac{u_{i-1}}{e_{i-1}}+\frac{u_{i+1}}{e_i}
                  -\frac{[i-1,i+1]}{e_{i-1}e_i}u_i.
\end{equation}
The kernel is the span of $\lambda$, by the three-term recurrence.
A disk is a column space of dimension three with a presentation
\begin{equation}\label{eq:disk}
 D_i=t_i(p_i^2,p_iq_i,q_i^2),\qquad
       \operatorname{col}\lambda\ \subset\ \operatorname{col} D\
                    \subset\ \ker(\mu^\T Q).
\end{equation}
Here $t_i\ne0$, the marks $[p_i:q_i]$ on the projective line are
distinct, and solutions are complex unless qualified. A disk is
ordered if it has a presentation with positive real weights and real
marks in cyclic order.

These are the three-row scattering equations with data
$\lambda,Q\mu$ in the convention of \cite[eqs.~(1.7)--(1.8)]{HKZ}.
Throughout, $k=1$ refers to the target dimension. In the notation of
\cite{HKZ} the sector has index three. The conic is familiar from the
connected prescription \cite{RSV,ABCT}. Cachazo, He and Yuan proved
that the number of solutions is Eulerian \cite{CHY}. It is also an
intersection number on the variety of $n$ points on a conic, where our
disks form a general fiber \cite[Remark~4.9]{ARS}. We give a derivation
suited to real continuation.

Our question concerns which permutations can be made \emph{near one
real segment}. Real parameters alone give none, since an interval has
no loops \cite[Theorem~3.3]{HR}. A loop on the whole complex line can
also move the ordered disk. The difference occurs already in
Figure~\ref{fig:quartic}.

\subsection{What counts as an exchange?}

Take the finite cover formed by continuing the generically simple
solutions on the parameter line. One may normalize the closure of
the generically finite family, keeping the components over the line.
Use regular endpoints, where all $\D$ disks are present and distinct.
At an ordinary real fold two sheets meet in the model
$z^2=\pm(t-t_0)$ and the other sheets are unramified. Each fold
has its own parameter. Missing coordinates of the marked chart at an
unramified point can be bypassed without a permutation.

\begin{theorem}[Sharp segment]\label{thm:main}
For every $n\ge6$ there is a nonempty Euclidean open set of positive
flags and nonconstant affine segments of strict targets with the
following properties.
\begin{enumerate}
\item All $\D=2^{n-3}-n+2$ disks are simple and real at both endpoints.
\item The only branching over the real segment consists of exactly
$2(\D-2)$ ordinary folds, each transverse to the parameter.
\item Inside every sufficiently small complex tube of the parameter
interval, continuation gives $S_{\D-1}$ on the nonordered disks
and fixes the ordered one.
\end{enumerate}
This is the smallest possible fold count for transitivity on these
$\D-1$ labels under the endpoint and ordinary branching assumptions.
The same lower bound applies to a nonlinear real analytic scan
extending to a neighborhood of its closed interval with a
generically unramified finite cover.
\end{theorem}

\begin{proof}[Proof of the lower bound]
Use a thin simply connected tube avoiding nonreal branch values.
Label from the left endpoint by small upper bypasses. Along each
regular real subinterval complex conjugation gives a constant
involution on the transported labels. An ordinary fold creates one
conjugate pair or destroys one. It preserves all other pairs. A
conjugate pair therefore returns to the real locus with the very
same labels, even when several nonreal intervals overlap. Both
endpoint involutions are trivial.

Small loops about the real branch values reached by these paths
generate the fundamental group of the punctured tube. A creation and
its destruction give the same transposition. Join their two labels
by one edge. Orbits of the generated group are graph components.
Connecting $\D-1$ vertices requires at least $\D-2$ edges, each
costing two fold parameters.
\end{proof}

The argument also explains why we will keep track of permutations
at places where \emph{no} fold occurs. If two nearby branches avoid
one another, their limiting names after the encounter can interchange.
That change determines which two labels meet at the next fold.

\lead{What the bound counts}
Solutions of the scattering equations can turn complex only where two
of them coincide \cite[Section~5]{CMZ}. Those places on one segment are
counted here. For instance $n=8$ requires 48, although just 24
transpositions suffice to generate $S_{25}$. The same parameter must
reach every required pair and avoid every unnecessary fold.
By the Riemann--Hurwitz formula $2(\D-2)$ is also the smallest number
of simple branch points for a connected cover of the sphere with
$\D-1$ sheets. Section~\ref{sec:sphere} explains the agreement.

\section{The surface and its ordered point}\label{sec:surface}

The conic calculation in this section follows \cite{Share}. We include
the details to specify what is being counted at a limiting conic and
to justify the one label that can never move on a small tube.

\subsection{A plane of quadratics}

Assume first that the directions of the $\lambda_i$ are distinct.
A third column $u$ completes $\lambda$ to a three-plane. Its rows
lie on a conic if they satisfy a quadratic equation in
$(\lambda_i,u_i)$. If the coefficient of $u_i^2$ is nonzero, translation
by a linear combination of the first two columns completes the square.
The compact equations for this chart are
\begin{equation}\label{eq:square}
 u_i^2=H(\lambda_i),\qquad
 (u,H)\sim(d u,d^2H),\quad d\ne0,\qquad
                    \mu^\T Qu=0 ,
\end{equation}
where $H$ is a binary quadratic. For nonsingular $H$ this is a smooth
conic, so parametrization recovers the marks and weights. The
parametrization is unique up to projective changes of parameter. We
describe precisely which points the completion misses.

Let $X\subset\bP^{n-1}$ be defined by the square equations alone,
$L=\bP(\ker Q)$, and $H_X$ the hyperplane class. Eliminating $H$
gives $n-3$ diagonal quadrics. They cut out a smooth surface. Indeed
squaring is finite onto a plane, and a relation among the gradients
would give a relation among the evaluations at the zero coordinates
of $u$. At most two distinct directions can be zeros, and their
evaluations are independent. After dividing by one evaluation, the
remaining ratios have independent square classes by the orders at
their individual lines in the plane of quadratics. This gives one
field over the generic point, hence irreducibility by finiteness and
pure dimension.

Projection $[u]\mapsto[Qu]$ extends to a morphism $\Phi$ from $X$
by removing the line $L$ once. Indeed $L$ is Cartier on $X$, and its
ideal is generated by the ambient linear equations of the line. The
two hyperplanes in~\eqref{eq:square} are arbitrary hyperplanes on
the quotient as $\mu$ varies. Their moving divisors have class
$H_X-L$. Adjunction gives $K_X=(n-6)H_X$ and $L^2=4-n$. Thus
\begin{equation}\label{eq:count}
               (H_X-L)^2=2^{n-3}-2+4-n=\D.
\end{equation}
Basepoint freedom and Bertini give a transverse general section.
It misses $L$, the vanishing-coordinate curves and all sign lines
over square quadratics.

\lead{No extra disks}
A conic with zero coefficient of the last square has
$u_i b(\lambda_i)=J(\lambda_i)$, with $b$ linear and $J$ quadratic.
If $b$ vanishes at one row then it divides $J$. This leaves at most
one exceptional coordinate after subtracting a linear column and
cannot give a smooth conic. Otherwise the class of $u$ modulo linear
columns is determined projectively by $b$, since all quadratics
modulo multiples of $b$ form a one-dimensional space. These classes
form at most a curve. Two general quotient hyperplanes miss the
curve. The generic transverse points of our surface give different disks.
Indeed any five distinct points of a smooth plane conic determine it,
so a second completed column of the same plane has the same center and
can differ only by scale. This proves the count for the marked
equations themselves. General choices of the two pairs are available
at a prescribed target by changing the four columns of $z$. Strict
positivity is an open condition.

\subsection{The real section}

\begin{lemma}\label{lem:order}
For every strict target there is one ordered disk. Its conic has
$H>0$ definite and the positive square roots. The solution is
simple and depends real analytically on the data. Its dependency
$c=Qu$ has a positive representative.
\end{lemma}

\begin{proof}
Represent the Veronese rows as symmetric positive semidefinite
matrices of rank one. A strictly positive row combination giving the
target gives a positive definite combination of these matrices,
annihilated by the two $\lambda$ coordinates. Send the combination to
the identity by congruence. The two coordinates then span the
traceless coordinates of a symmetric matrix. The trace of a positive
rank-one matrix is the Euclidean norm of its diagonal difference and
twice its off-diagonal entry. This gives the asserted square
description of any ordered solution. Conversely send $H$ to the
identity by an oriented basis change and divide each row by its
positive square root. The directions now have unit length.
Half their successive angles give the ordered Veronese parameters.

Consider on the projective disk of positive definite quadratics
\[
               [H]\longmapsto[Z^\T Qu(H)],\qquad
                  u_i(H)=\sqrt{H(\lambda_i)} .
\]
Its image lies in the two-dimensional section of the target
annihilating the two fixed $\lambda$ functionals. The preimages of
the chosen target satisfy~\eqref{eq:square}. Positive row rescaling
by a diagonal matrix $B$ sends $Q$ to $B^{-1}QB^{-1}$, and an
oriented $\lambda$ basis change divides $Q$ by its determinant.
In the unit frame write the angles as $\theta_i$, consecutive gaps
$2\delta_i\in(0,\pi)$. Then
\[
                 (Q\mathbf 1)_i=\tan\delta_{i-1}+\tan\delta_i>0 .
\]
This puts the image in the strict section.

At the boundary $u_i=|\lambda_i b|$ for a nonzero column $b$.
Here $Qu$ is nonnegative and nonzero, since no nonzero linear
column can be nonnegative on a full turn. Away from the two changes
of sign the local linear column is killed by $Q$. Thus the support
lies on two cyclic pairs, hence in a facet by the five-row determinant
signs. Overlapping pairs fit in four consecutive positions. Cases
with zero evaluations follow by continuity. The map to the open
section is proper.

For the differential, include the scale of $H$. In the unit frame
the tangent columns of $u$ span samples of
$\psi(\theta)=A+B\cos 2\theta+C\sin 2\theta$. Their images under $Q$
are independent, since a trigonometric polynomial of degree two
vanishing at five distinct angles is zero. Each nonzero image has at
most four cyclic sign changes, ignoring zeros. To see this, put
$F=\psi+\psi''$. Integration by parts yields
\begin{align*}
 (Q\psi)_i={}&
 \int_{\theta_{i-1}}^{\theta_i}
 F(t)\frac{\sin(t-\theta_{i-1})}{\sin(\theta_i-\theta_{i-1})}\,\dd t\\
 &+\int_{\theta_i}^{\theta_{i+1}}
 F(t)\frac{\sin(\theta_{i+1}-t)}{\sin(\theta_{i+1}-\theta_i)}\,\dd t.
\end{align*}
Insert all zeros of $F$ into the cyclic list. On the refinement each
nonzero result takes its sign from an adjacent interval, in cyclic
order. There are at most four changes. Removing a new angle
$\beta$ between $\alpha,\gamma$ distributes its entry to the two
neighbors with weights
$\sin(\gamma-\beta)/\sin(\gamma-\alpha)$ and
$\sin(\beta-\alpha)/\sin(\gamma-\alpha)$, by~\eqref{eq:q}.
Both are positive, so no additional change can occur.

In contrast, any nonzero vector of $\ker Z^\T$ has six alternating
nonzero entries in order. Take a vertex of the intersection of the
kernel with its closed sign orthant, retaining zeros and fixing the
$\ell^1$ norm to one. At most six entries are supported, by the six
linear equations. Five rows are independent, so exactly six occur
and their cofactor signs alternate. This gives at least six cyclic
changes in the original vector. The differential including scale
therefore has rank three. The proper local diffeomorphism from the
open disk covers the connected open section, and that section is
convex in the normalized target chart. The covering is one-to-one.
The implicit function theorem gives the claimed analytic dependence.
\end{proof}

\section{Four folds on a rational hexagon}\label{sec:six}

Consider the matrix and target
\[
 (\one,U,V,H,R)=
 \begin{pmatrix}
 1& 2& 0& 2& 0\\
 1& 1& 1&-1& 1\\
 1&-1& 1&-1&-1\\
 1&-2& 0& 2& 0\\
 1&-1&-1&-1& 1\\
 1& 1&-1&-1&-1
 \end{pmatrix},
 \qquad Y=(1,u,-1/4,0,0),\qquad -1\le u\le1 .
\]
For the flag replace $U$ by $U-R/2$. This shear preserves the
target coordinates on this segment. The five-row minors are all 48
and the lower three-row minors are positive. The solutions of
$Z^\T c=12Y^\T$ form the pencil
\[
 w=2\one+uU-3V/4,\qquad c_i=w_i+(-1)^{i-1}x .
\]
At both endpoints $\min_{i\ {\rm odd},\,j\ {\rm even}}(w_i+w_j)=1/4$.
The sums are affine, so the lower bounds for $x$ from odd labels
stay below the upper bounds from even ones. This gives a strict target
for every $u$.

\subsection{The equation on the whole pencil}

Use $\lambda=(U-R/2-u\one,V+\one/4)$ and
\[
            g_i=\sum_{j<i}c_j[ji],\qquad
                   (a_i,b_i,g_i)=(\lambda_i,g_i).
\]
Then $Qg=c$ by expansion and $\lambda^\T c=0$. The two vectors
$w$ and the alternating vector span the kernel of
$(\lambda,\mu)^\T$, so including $x=\infty$ exhausts the projective
possibilities for the third column modulo $\lambda$. The conic test
is the six-row evaluation determinant
\[
 \det(a_i^2,a_i b_i,b_i^2,a_i g_i,b_i g_i,g_i^2)_{i=1}^6
      =-\frac{\prod_i e_i}{128}P(u,x)
\]
with
\begin{align}
 P(u,x)={}&64ux^4+(768u^2+576)x^3+(3852u-3264u^3)x^2\notag\\
       &+(-5248u^4+36184u^2-62325)x
                +7680u^5-21472u^3+10460u .\label{eq:six}
\end{align}
Regard $P$ as a binary quartic in $x$. At either endpoint the
twenty three-row determinants of $(a,b,g)$ and the leading five-by-five
minor of the evaluation matrix are each coprime to $P$. These small
polynomial divisions are in \data{checks/six/six.py}. They imply a
unique conic with nonzero last-square coefficient. It is smooth, as
no two lines cover the six points without a collinear triple. Thus the
quartic counts actual disks at the ends and at general parameters.
We use the projective roots for continuation.

\subsection{The labels at the four folds}

Write $\Disc_x P=4096 F(u^2)$, where $\deg F=9$. In order of
increasing degree the signs of the coefficients of
$(1+z)^9 F(z/(1+z))$ are
\[
                  +\ \minus\ \minus\ \minus\ \minus\
                      +\ +\ +\ +\ +.
\]
The signs of $F$ at $0,1/4,1$ are $+,-,+$. Descartes' rule therefore
gives two simple roots in $(0,1)$, with square roots
$0<\alpha<1/2<\beta<1$. The only branch parameters on the segment
are $-\beta,-\alpha,\alpha,\beta$, each giving one ordinary fold
by simplicity of the discriminant. At $u=1$ the signs at
$x=-24,-12,-3,1,5$ alternate starting with $+$. All four roots
are real. The other end follows by $P(-u,-x)=-P(u,x)$.

At $u=0$, $P=9x(64x^2-6925)$. The four projective roots are
\[
                 0,\quad -L,\quad L,\quad\infty,
                   \qquad L=\sqrt{6925}/8 .
\]
Only the first has a positive dependency. It is the ordered label
by Lemma~\ref{lem:order}. At infinity the derivative of $1/x$
with respect to $u$ is $-1/9$. For $0<u\le1/2$ we have
$P(u,0)>0>P(u,1)$. Indeed the only negative term of $P(u,0)/u$
has magnitude at most $5368$, and in $P(u,1)$ the positive terms
are bounded by $7680/32+36952/4+14376/2<61749$. Since the leading
coefficient is positive, two positive roots survive up to and including
the first fold. The two negative roots, starting from $-L$ and
$\infty$, cannot cross zero or infinity before meeting. They meet
at $\alpha$ and return together at $\beta$.

Reflection gives the pair $L,\infty$ on the left. This is the
three-vertex tree $-L\,\text{---}\,\infty\,\text{---}\,L$ in
Figure~\ref{fig:quartic}. If the marked chart excludes the center,
identify the labels from a nearby regular base by the simple
projective continuation. The group on a thin tube is $S_3$.

\lead{Farther away}
The group on the entire complex line is $S_4$. Otherwise it fixes
the ordered label, since a transitive group containing $S_3$ has
order at least $24$. The ordered root would then be the only one
that is a rational function of $u$. Its coefficients would be
rational numbers, since automorphisms of $\C$ permute the roots of $P$.
A pole at $u=1$ is impossible. Yet $P(1,x)$ has leading coefficient
one and no root modulo three. The full discriminant has degree 18 and
is squarefree. Substituting $x=uz$ and taking the coefficient of $u^5$
gives $64(z-4)(z-1)(z+2)(z+15)$, so the normalized cover is unramified
at infinity. Its genus is six.

\section{Eighteen folds with seven rows}\label{sec:seven}

With seven rows there are eleven disks. Connecting ten of them takes
at least eighteen folds, and the segment
\[
 Z=\begin{pmatrix}
 1&-5&-2& 1& 4\\
 1&-2&-4&-1& 6\\
 1& 1&-3& 0&-1\\
 1& 2& 0& 2& 0\\
 1& 1& 3& 0& 1\\
 1&-2& 4&-1&-6\\
 1&-5& 2& 1&-4
 \end{pmatrix},\qquad
 Y=(1,0,t,0,0),\qquad \abs t\le\tfrac{14}5,
\]
has exactly that many. Reversing the rows and the signs of the
third and fifth columns gives the same matrix and replaces $t$ by $-t$.

\begin{proposition}\label{prop:seven}
These data have the three properties of Theorem~\ref{thm:main} for
$n=7$. The targets are strict for $\abs t<17/6$. To three decimals
the folds are at
\[
 \pm t\,=\,0.425,\ 0.556,\ 0.675,\ 0.994,\ 1.163,\ 1.524,\ 1.667,\
          2.031,\ 2.772 .
\]
The pairs of disks that meet there are those of
Figure~\ref{fig:seven}. They form a tree on the ten nonordered disks.
\end{proposition}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{seven.pdf}
\caption{\textbf{Nine pairs and eighteen folds.}
Each line follows one disk, drawn where it is real. At a fold two
lines end together. The same two return together at another fold. The
arcs on the right repeat the nine pairs. They connect all disks but
the ordered one. At isolated parameters marks of a disk can meet, as
the marks $4$ and $6$ of four disks do at $t=2$. Its line runs on.
Names are carried along the segment by small detours above the real
critical values. The reflection $(t,q)\mapsto(-\bar t,-\bar q)$ keeps
such detours and exchanges $i$ with $i'$.}
\label{fig:seven}
\end{figure}

\begin{proof}
The programs in \data{checks/seven} carry out the exact algebra and
the interval arithmetic in this proof. The ordered three-row minors
of the first three columns are at least $6$ and the five-row minors
at least $144$. Each facet of the cone of the rows is spanned by two
disjoint cyclic pairs. The fourteen determinants of such rows with $Y$
are affine in $t$, and they have the right signs exactly for
$\abs t<17/6$.

\lead{One polynomial for all disks}
Scale the dependency $c=Qu$ of a disk so that $c^\T Z=Y$. It is
determined by $p=c_4$ and $q=c_7-c_1$. The seven completed rows lie
on a conic if the seven Veronese determinants without one row vanish.
Eliminate $p$ from two of them. All factors of the result are at
most linear in $q$, except one. This factor $F(t,q)$ has integer
coefficients, $100$ terms and degree eleven in $q$. It is irreducible,
and $F(-t,-q)=-F(t,q)$.

At $t=14/5$ it has eleven simple real roots. Modulo $F$ one can
express $p$ as a polynomial in $q$ for which all seven determinants
vanish and no three completed rows are collinear. So these are eleven
real disks. The determinants have no other common zero for this $t$,
neither where another factor of the result vanishes nor at infinity
in the $(p,q)$ plane. At each of the eleven the Veronese matrix has
rank five, so two determinants suffice nearby, and two of them have
independent gradients. Hence there is just one disk near each of them
for every $t$ close to $14/5$, and there are no others. No other
factor vanishes at the eleven points, so these disks lie on $F=0$. By
continuation they stay there along the whole line, and for general
$t$ they are all disks. At one of the eleven roots all seven entries
of $c$ are positive. By symmetry the same holds at $t=-14/5$.

\lead{The folds}
The discriminant of the binary form $F(t,\cdot)$ is a constant times
\[
                         t^6\,B(t)\,M(t)^2 ,
\]
where $B$ and $M$ are irreducible of degree $108$ and $96$. At each
zero of $B$ it vanishes to first order, which means one ordinary fold.
At each zero of $M$ just one pair of roots coincides. Since the
discriminant vanishes there to second order, the two sheets cross
without branching. At the origin three roots meet with different
slopes. So the zeros of $B$ are the only branch values. Exactly
eighteen of them are real with $\abs t<17/6$. They are the values
in the statement.

\lead{The pairs}
Follow the eleven roots from $t=14/5$ to the left and pass above
every real zero of the discriminant and of the leading coefficient.
These detours stay within $0.084$ of the real axis. The nonreal zeros
of $B$ with $\abs{\operatorname{Re}t}\le14/5$ are farther than $0.3$
from it. So no detour passes above one of them.
Each step covers a disk $\abs{t-t_0}\le r$ by eleven tubes
\[
            q=x+v(t-t_0)+hz,\qquad \abs z<1 .
\]
Expand $F$ in powers of $(t-t_0)/r$ and $z$. If the coefficient of
$z$ exceeds the sum of the absolute values of all others, then by
Rouch\'e's theorem each tube holds exactly one root for every such $t$.
Consecutive steps share a parameter at which the tubes of each step
are disjoint, and there each tube of one step meets just one tube of
the next. This carries the names along. At a real parameter complex
conjugation permutes the tubes and shows which roots are real. Hence
it also shows which pair changes at a fold. The symmetry gives the
left half from the right half. The outcome is Figure~\ref{fig:seven}.
\end{proof}

\lead{Farther away}
On the entire complex line the group is $S_{11}$. Otherwise it would
fix the ordered disk, as in the case of the hexagon. The ordered root
would be the only rational function of $t$ among the eleven roots.
Its coefficients would be rational numbers, although $F$ is
irreducible.

\section{A tree made from two forests}\label{sec:map}

Here is the plan for the general construction. Put
\[
       j=n-5,\qquad N=2^j-1,\qquad \D=4N-j+1.
\]
At a common real base there will be one ordered label $f_\emptyset$,
three labels $f_S,H_S,U_S$ for each nonempty subset
$S\subseteq\{1,\dots,j\}$, and one label $V_S$ for each nonsingleton.
We speak of a \emph{join} when a pair of folds connects two previously
different components. Representatives within those components can depend
on the earlier detours.

\begin{picturebox}
\includegraphics[width=\linewidth]{forest.pdf}
\captionof{figure}{\textbf{How the two parts fit.} For $j=3$, the
ordered disk is omitted. Write $13$ for $\{1,3\}$. Connect the
components indicated by the red edges on one part of the segment,
then those indicated in green on the other. Crossings of drawn edges
carry no identification. Edges between components can use any
representatives. For instance the top left edge puts $V_{123}$
in the component of $H_1$.}
\label{fig:forest}
\end{picturebox}

\noindent
On the first part each $H_S$ joins $U_S$. Each $V_S$ attaches to
some such pair. Finally the $j$ singleton pairs join in succession.
This costs $N+(N-j)+(j-1)=2N-1$ joins. The $f_S$ remain separate.

On the last part every $f_S$ for $S\ne\emptyset$ joins $H_S$.
Deleting the least element of each nonsingleton then gives a join
between the two corresponding groups. These $2N-j$ joins connect
all sets with a common last index. Every one of the $4N-j$ moving
labels is now connected, with precisely one fewer join than labels.

\lead{The geometric difficulty}
The two parts use different limits of a single straight line.
Between them we need a stretch where \emph{all} disks are real
and distinct and the two labelings agree. Moreover we must
distinguish meetings that open into a nonreal interval from
meetings that leave two real branches. A single extra nonreal
interval would spoil sharpness.

\section{A positive frame with two variable angles}\label{sec:frame}

We now specify the external frame, the target segment and the order of
the small choices. At no stage of a single experiment do we change the
external rows.

\subsection{A chain with one large knot}

Fix $X=2/3$, $y_i=X/3^i$ for $1\le i\le j$. Put
$C=X(1-X)$ and use the kernel
\[
                  K(x,z)=\min(x,z)(1-\max(x,z)).
\]
There is one knot of weight 1 at $X$, and $j$ lighter knots of weights
$\epsilon h_i$ at $y_i$. The $h_i$ are positive, and the multipliers
satisfy $0<\nu_1<\cdots<\nu_j$. Set
\begin{align*}
 F(x)&=K(x,X)+\epsilon\sum_i h_iK(x,y_i),\\
 G(x)&=-\epsilon\sum_i h_i\nu_iK(x,y_i).
\end{align*}
Use two special rows $A,D$ and then $j+3$ rows in the order
$1,X,y_1,\dots,y_j,0$. The initial matrix has rows
\begin{equation}\label{eq:rows}
 A=(1,0,0,0,0),\quad D=(1,1,0,0,0),\quad
 Z(x)=(1,x,1,x+\gamma G(x),F(x)).
\end{equation}
Take $\epsilon>0$ before $\gamma>0$. A small change to the first
column at the very end makes all the required minors positive.

\begin{lemma}\label{lem:flag}
For each fixed choice of the knots, $h_i,\nu_i,\epsilon$ as above,
and all sufficiently small $\gamma>0$, the rows~\eqref{eq:rows}
are limits of positive flags.
\end{lemma}

\begin{proof}
On the chain $(1,x,F)$ has positive ordered three-minors by strict
concavity at the knots and decreasing order. For an ordered
four-minor of $(x,1,G,F)$, put the extreme rows first, using two swaps.
Eliminate the first two entries of both middle rows. The leading
two-minor is positive. Between the extremes $u<v$ the residual
kernel obtained by subtracting the endpoint interpolant is zero for
knots outside the interval and is
\[
            \frac{(\min(x,z)-u)(v-\max(x,z))}{v-u}
\]
inside it. Positive scalings reduce this to $\min(s,t)$ in the
coordinate $(x-u)/(v-x)$. Its two-minors on equally ordered lists
are nonnegative. On the sorted union of the lists the minimum matrix is
a lower triangular matrix of ones times the diagonal of successive
increments times the transpose of that matrix. Expand by minors and
reverse both lists. In the residual two-minor a pair of knots contributes
their weights times the difference of their multipliers from the list
$0,-\nu_1,\ldots,-\nu_j$, times a nonnegative kernel minor. The
difference is positive. The two middle knots give a strictly positive
term. This proves strict positivity of the four-minor.

Five-minors with both special rows are positive already at
$\gamma=0$, by the three-minor calculation. Those with exactly one
are $\gamma$ times the four-minors just treated. Lower three-minors
involving special rows are positive. On chain row $r$ in the given
order change the first column to
\[
                   1-\rho F(x)+\xi^r,\qquad 1\le r\le j+3 .
\]
First take $\rho>0$ small with $\xi=0$. The lower chain minors become
strict by the signs of $(-F,x,1)$, while dependence still kills the
chain five-minors. Their first nonzero coefficients in $\xi$ now
come from their first selected rows and are positive by the four-minor
test. Take $\xi>0$ sufficiently small.
\end{proof}

\subsection{The target and one parameter}\label{sec:parameters}

Write $0<a<1$, $p=r-a>0$, $q=a-d>0$, and set
\begin{equation}\label{eq:target}
          \eta=(1+r-d)^{-1},\qquad Y=(1,\eta r,\eta,\eta a,\eta w).
\end{equation}
At $\gamma=0$ any point $(a,w)$ inside the chain polygon has a
positive convex representation using all chain points $(x,F(x))$.
Give the chain total mass $\eta$ and give $D,A$ masses $\eta p,\eta q$.
These represent $Y$ exactly. For $\gamma>0$ use the deformed polygon
with points $(x+\gamma G(x),F(x))$. The required original mean
abscissa differs from $a$ by $O(\gamma)$, so the two other masses
divided by $\eta$ change by $O(\gamma)$.

In the construction take $a_0=1/2$ and $0<\sigma<(1-X)/4$.
Our line has
\begin{equation}\label{eq:line}
 \boxed{\quad
 r=1+s,\qquad d=-\frac{\gamma u}{1-a_0}-\kappa s,\qquad
       a=a_0-\delta s,\qquad w=\sigma a .\quad}
\end{equation}
Here $u,\kappa$ are small positive constants. In particular
\[
             \eta s=\frac{1-(2+\gamma u/(1-a_0))\eta}{1+\kappa}.
\]
Every affine coordinate of $Y$ is affine in $\eta$ itself.
The analysis will use three ranges.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Part & Limiting coordinates & Task\\
\midrule
First & $s=-\gamma c/a_0,\quad a=a_0$ & Join $H,U,V$\\
Connecting interval & $0\le s\le\infty,\quad a=a_0$ & Match all labels\\
Last & $1/s=0,\quad a$ decreasing & Join $f,H$\\
\bottomrule
\end{tabular}
\end{center}
The first calculation increases $c$ from zero, so it describes the
left part in reverse. The last two ranges meet at an ideal point of
the coordinates. Only the normalized equations are used there. A
single small $\delta>0$ rounds this corner in $(1/s,a)$ while
preserving a straight line in $Y$. Section~\ref{sec:line} will give
the precise interval, verify strictness and place all small choices
in order.

\subsection{The exact equations}

Simultaneously scale rows of $\lambda,\mu$ and the completed column,
change bases of either column pair or add $\lambda$ columns to $\mu$.
These operations preserve the disk equations, since $Q$ transforms by
inverse diagonal factors on both sides under row scaling, kills
$\lambda$ and changes by the reciprocal determinant under the first
basis change. In~\eqref{eq:target} replace the first direction column
by $(1-\eta)\lambda_1+\eta r\lambda_2$ and the upper pair by
$(1-\eta)(\mu-\lambda_2(a,w))$, where the subscripts denote columns.
Divide both special rows by $\eta$ and the chain rows by $1-\eta$.
The result is
\begin{equation}\label{eq:chart}
 \begin{array}{c|cc}
    &\lambda&\mu\\ \hline
 A&(-r,-1)&(0,0)\\
 D&(-d,-1)&(0,0)\\
 x&(x,1)&(x+\gamma G(x)-a,F(x)-w).
 \end{array}
\end{equation}
The three adjacent brackets at the joins are $r-d,1-d,r$, all positive.
We allow nonconsecutive directions to agree projectively.

Write $t=u(0),v_1=u(1)$ for the two endpoint evaluations and
$T(x)=(1-x)t+xv_1$. Use $u_X$ at $X$ and $u_i$ at $y_i$. The
quadratic at $(x,1)$ is $T(x)^2-Lx(1-x)$. Its remaining values give
\[
  u_z^2=T(z)^2-Lz(1-z)
       \quad(z=X,y_1,\ldots,y_j),\quad
  u_A^2=T(r)^2-Lr(1-r),\quad u_D^2=T(d)^2-Ld(1-d),
\]
where $u_{y_i}=u_i$. Introduce
\begin{align*}
 P&=(u_A+t)/r=g+h,\quad R=(u_D+v_1)/(1-d)=g-h,\quad m=t-ag,\\
 k_*&=\tfrac12\sum_i h_i(T(y_i)-u_i),\qquad
 J=-\tfrac12\sum_i h_i\nu_i(T(y_i)-u_i).
\end{align*}
The $h_i$ are constants, while $h$ is a coordinate. Pairing $Qu$
with the functions $1,x,K(x,z)$ supported on the chain gives
$P+R,t-v_1+R,T(z)-u_z$, respectively, by~\eqref{eq:q}. Thus
$\mu^\T Qu=0$ is exactly
\begin{equation}\label{eq:linear}
 \begin{aligned}
    T(x)&=m-hx+g[a+(1-2a)x]+2\gamma\epsilon Jx,\\
    u_X&=T(X)+2\epsilon k_*-2wg .
 \end{aligned}
\end{equation}
In particular
\begin{align}
 u_A+T(r)&=2r((1-a)g+\gamma\epsilon J),\notag\\
 u_D+T(d)&=2(1-d)(ag-\gamma\epsilon J).
 \label{eq:special}
\end{align}
All quantities representing evaluations have weight one and $L$
has weight two under their common scaling.

\section{A quadratic or cubic for every subset}\label{sec:blocks}

At the first end of the segment keep $a=a_0$, $w=\sigma a$.
For now use two controls $b,c$ in a compact set, setting
\begin{equation}\label{eq:controls}
            r=1-\gamma c/a,\qquad d=\gamma b/(1-a).
\end{equation}
In the limit $\gamma=0$ each special direction coincides
projectively with an endpoint of the chain. Two scales of the solutions
appear. All divisions below describe continuations from positive
scales. We need no assertion that the unscaled equations at a singular
limit have only isolated solutions.

\subsection{The finite labels}

Set $g=1$ and first take $\gamma=\epsilon=0$. Equations
\eqref{eq:special} and the special squares give
$T(1)=1-a$ and $T(0)=a$, solving invertibly for $m=h=0$.
Write $B=a(1-a)$, $E=a(1-X)$ and $F_0=(1-a)X$. Then
\[
           u_X=E+F_0-2w>0,\qquad
           LC=4w(E+F_0-w),\qquad
           1-\frac{L}{4B}=\frac{(E-w)(F_0-w)}{EF_0}\in(0,1).
\]
In particular the quadratic is positive definite. At every light knot
we may choose either sign, independently. The derivative of each
square equation in its own evaluation is nonzero. These $2^j=N+1$
simple real solutions persist uniformly on the compact control set.
Call them $f_S$, with $S$ the negative light signs. All evaluations
are positive at $f_\emptyset$, so after the final positive perturbation
it gives the ordered disk.

\subsection{The other labels}

Now put $g=\gamma\epsilon H$, $L=4\epsilon Z_*$, working projectively
in $(m,h)$. The letter $H$ here is a scalar. The heavy square and the
two special squares divide by $4\epsilon$, $4r\gamma\epsilon$ and
$4(1-d)\gamma\epsilon$, respectively. Using~\eqref{eq:special} gives
\begin{equation}\label{eq:divided}
\begin{aligned}
 C Z_*&=(w\gamma H-k_*)[T(X)+\epsilon(k_*-w\gamma H)],\\
 cZ_*/a&=((1-a)H+J)[T(r)-r\gamma\epsilon((1-a)H+J)],\\
 bZ_* /(1-a)&=(aH-J)[T(d)-(1-d)\gamma\epsilon(aH-J)].
\end{aligned}
\end{equation}
These are analytic at zero scales. Away from the light knots
$m=hy_i$, choose light signs relative to $m-hy_i$, reversing precisely
a nonempty set $S$. The light squares and the definitions of $k_*,J$
eliminate the light evaluations and the two sums analytically, since
at zero scales $T$ is independent of $J$. Put
\begin{equation}\label{eq:means}
\begin{aligned}
 A_S&=\sum_{i\in S}h_i,&
 M&=\sum_{i\in S}h_i y_i/A_S,&
 \bar\nu&=\sum_{i\in S} h_i\nu_i/A_S,\\
 M'&=\frac{\sum_{i\in S}h_i\nu_i y_i}{A_S\bar\nu},&
 \alpha_S&=C\bar\nu .
\end{aligned}
\end{equation}
The dependence of $M,M',\bar\nu$ on $S$ is understood. Opposite
ordering of $y_i$ and $\nu_i$ gives $M'<M$ for every nonsingleton,
by expanding the covariance as a sum over pairs.

At zero scales $k_*=A_S(m-hM)$ and $J=-A_S\bar\nu(m-hM')$.
The first equation of~\eqref{eq:divided} determines
$Z_*=-(m-Xh)k_*/C$. One of the remaining two determines $H$
since $m$ and $m-h$ cannot both vanish. Eliminating $H$ gives
$Z_*[b(h-m)+cm]+Jm(h-m)=0$, or
\begin{equation}\label{eq:cubic}
\boxed{\ (m-Mh)(m-Xh)[b(h-m)+cm]
                +\alpha_S(m-M'h)m(h-m)=0.\ }
\end{equation}
At a singleton $S=\{i\}$ omit the factor $m-y_i h$. We will check
this omission on the actual equations when the retained root reaches
$y_i$. A crossing of $h=0$ is handled in the chart $m=1$.

\lead{Naming the base}
At $b=c=0$ the retained roots $m/h$ are $0,1$ and, for a
nonsingleton, $M'$. Call them $H_S,U_S,V_S$, respectively. The
weights will ensure that $M'$ for a nonsingleton avoids every knot.
At the same ratio, different sign sets still give distinct points
unless a light evaluation vanishes. Off these vanishing evaluations
a nonempty reversal takes us off the line of linear columns. The
other scale, with $g=1$ and $m,h$ tending to zero, is separate.
Thus the number already exhibited is
\[
             2^j+2j+3(2^j-1-j)=4N-j+1=\D.
\]
The count will continue with multiplicities across every fold.
The implicit function theorem applies at each simple retained root,
since the preceding eliminations are invertible for positive scales.
We next arrange the signs of all encounters on the way out of this
base.

\section{Choosing which meetings open}\label{sec:tune}

Start with $b=0$, and let $c$ increase from zero to a fixed
$c_+>C(1-y_1)/(X-y_1)$. In the chart $h=1$ multiply the
left side of~\eqref{eq:cubic} by $A_S$. This gives $mF_S(m)$ with
\begin{equation}\label{eq:F}
 F_S(m)=\sum_{\ell\in S} h_\ell(m-y_\ell)
               [c(m-X)+C\nu_\ell(1-m)] .
\end{equation}
Keep the singleton factor in this formula when differentiating away
from its own knot. The notation $F_S$ concerns this polynomial alone.

For $i\notin S\ne\emptyset$ the two sets $S$ and $S+i=S\cup\{i\}$
have the same value in~\eqref{eq:F} at $m=y_i$. Set
\begin{align*}
 R_i&=\frac{C(1-y_i)}{X-y_i},\qquad
 \beta_i=\frac{1-X}{(1-y_i)(X-y_i)},\qquad T_i=\{i,\ldots,j\},\\
 D_i(S)&=\sum_{\ell\in S}h_\ell(y_i-y_\ell),\qquad
 t_i(S)=\frac{\sum_{\ell\in S}h_\ell(y_i-y_\ell)\nu_\ell}{D_i(S)} .
\end{align*}
In local calculations abbreviate the last two by $D_*,t_*$. The
common value is zero at $c=R_i t_*$, uniquely if $D_*\ne0$.
At this parameter let $d_S=F'_S(y_i)/(C(1-y_i))$, with the prime
denoting differentiation in $m$ at fixed $c$. Then
\begin{equation}\label{eq:derivatives}
 d_S=\beta_i t_*D_*+\sum_{\ell\in S}h_\ell(\nu_\ell-t_*),
       \qquad d_{S+i}=d_S+h_i(\nu_i-t_*).
\end{equation}
We arrange for only $j-1$ of these meetings to give folds.

\begin{lemma}[Choice of multipliers]\label{lem:choice}
For sufficiently small $\tau>0$ take $h_i=\tau^{i-1}$. There are
positive increasing $\nu_i=1+O(\tau)$ such that at every meeting
$d_S$ has the sign of $D_*$, the two derivatives are nonzero and
different, and
\[
             D_*d_Sd_{S+i}>0\quad\Longleftrightarrow\quad
                          i<j,\quad S=T_{i+1}.
\]
All tests are strict on an open set. Both means $M,M'$ for a
nonsingleton of first index $k$ lie strictly between $y_{k+1}$ and $y_k$.
\end{lemma}

\begin{proof}
The assertion about means follows from the largest weight and the
distinct participating knots. Write $k=\min S$. Uniformly over the
finite lists at this fixed size,
\[
      D_*/h_k\longrightarrow y_i-y_k,\quad t_*\longrightarrow1,
                \quad d_S/h_k\longrightarrow\beta_i(y_i-y_k).
\]
For $i>k$ the derivative stays negative on adding $i$ because
$h_i/h_k\to0$. For $i<k$ the remaining test is to decide the sign of
\[
 d_{S+i}=h_i(\nu_i-L_i(S)),\qquad
                  L_i(S)=t_*-d_S/h_i .
\]
The threshold on the right does not involve $\nu_i$.

Set $\nu_j=1$, which suffices when $j=1$. Write
$B_i=\beta_i(y_i-y_{i+1})$ for $i<j$. The single comparison for
$i=j-1$ has threshold $1-\tau B_{j-1}$. Take
$\nu_{j-1}=1-\tau B_{j-1}/2$. Continue downwards. Suppose that
\[
 \nu_{r+1}-\nu_r=\tau A_r^*+O(\tau^2),\qquad
 A_{j-1}^*=B_{j-1}/2,\quad A_r^*=B_r\quad(i<r<j-1).
\]
For $S\subseteq T_{i+1}$ missing $i+1$, the mean $t_*$ is at
least $\nu_{i+1}$ and $d_S/h_i=O(\tau^2)$. For $S$ containing
$i+1$ we have $t_*=\nu_{i+1}+O(\tau^2)$ and
\[
                      L_i(S)=\nu_{i+1}-\tau B_i+O(\tau^2).
\]

\emph{Adding any missing $\ell>i+1$ to this latter set strictly
lowers the threshold.} Indeed the change of $t_*$ is
\[
              \frac{h_\ell(y_i-y_\ell)(\nu_\ell-t_*)}
                   {D_*+h_\ell(y_i-y_\ell)}.
\]
By~\eqref{eq:derivatives}, after division by $h_\ell$ the change
in $d_S$ tends to $\beta_i(y_i-y_\ell)$. The old terms multiplying
the change of mean contribute $O(\tau)$ after that division. Hence
\[
 \lim_{\tau\downarrow0}
 \frac{L_i(S+\ell)-L_i(S)}{h_\ell/h_i}
 =(y_i-y_\ell)\left(
       \frac{\sum_{r=i+1}^{\ell-1}A_r^*}{y_i-y_{i+1}}-\beta_i\right)<0 .
\]
Here $\beta_r<\beta_i$ for $r>i$, so the numerator in the fraction
is at most $\beta_i y_{i+1}<\beta_i(y_i-y_{i+1})$. The rescaling
is important even though the number of indices is finite. A distant
last member may change the threshold by much less than $\tau^2$.

Thus $L_i(T_{i+1})$ is the unique minimum. Choose $\nu_i$ halfway
between this minimum and the lesser of $\nu_{i+1}$ and the least
threshold of a nonempty proper subset of $T_{i+1}$. The proper
singleton $\{i+1\}$ shows that both ends have expansion
$\nu_{i+1}-\tau B_i+O(\tau^2)$. This proves the induction and
the required signs. Finally $\nu_i\ne t_*$ by strict ordering when
$i<k$, and for $i>k$ by $t_*=\nu_k+O(\tau^2)<\nu_i$.
\end{proof}

\section{The order of the encounters}\label{sec:levels}

In the limit $\tau\downarrow0$ the relevant levels separate as
\[
                    0<C<C/X<R_j<\cdots<R_1<c_+ .
\]
Take disjoint small neighborhoods of these levels. Fix $\tau$
sufficiently small. For $k=\min S$, put $\alpha=\alpha_S$. The
moving part of $mF_S$ at $b=0$ is
\begin{equation}\label{eq:quadratic}
 \frac{F_S(m)}{A_S}
   =(m-M)[(c-\alpha)m+\alpha-cX]+\alpha(M-M')(1-m).
\end{equation}
The stationary root of $mF_S$ is zero.

\subsection{One interval for every nonempty set}

Near $C$ a root passes through infinity at $c=\alpha$.
This passage is simple in the reciprocal chart, since the linear
coefficient of the quadratic tends to $C(1-X)$ there. For a
singleton use its divided linear equation instead.
Near $C/X$ the moving root crosses zero at
\[
                        c_{0,S}=\alpha M'/(MX).
\]
At that point $F'_S(0)/A_S\to-y_k C(1-X)/X<0$ and
$\partial_c F_S(0)=A_S MX>0$. These are transverse meetings of
two roots. In the unreduced cubic~\eqref{eq:cubic} the quadratic
coefficient at the meeting is negative and the derivative in $b$
is positive. For a singleton the omitted factor is a unit here.

Use the line
\begin{equation}\label{eq:tilt}
             b=-u+v c,\qquad u>0,\qquad 0<v c_+<u/2.
\end{equation}
For sufficiently small $u$ every meeting at zero opens into one
nonreal interval bounded by two simple folds. In fact the local
critical value in $m$ at $b=0$ has a strict quadratic minimum of
zero as a function of $c$, since the two real graphs cross
transversely and the coefficient of $m^2$ is negative. The displaced
value is strictly negative at the old crossing by the positive
$b$-derivative. Its curvature and its positive values on the two
ends of a small neighborhood persist. This proves the assertion
also for the tilted path.

\subsection{A second interval for a nonsingleton}

For $|S|\ge2$, the discriminant of~\eqref{eq:quadratic} in $m$ is
quadratic in $c$, with leading coefficient $(X-M)^2$. Its limit is
a square with a double zero at $R_k$. At $c=\alpha(1-M)/(X-M)$
the equation becomes
\[
                  (c-\alpha)(m-M)^2+\alpha(M-M')(1-m)=0 .
\]
Its discriminant is strictly negative when $\tau$ is small, since
$M-M'>0$ tends to zero, $M\to y_k<1$ and $c-\alpha$ stays positive.
There are exactly two simple discriminant zeros, both near $R_k$.
The roots on the real side before this nonreal interval are below
$M$, and after it they are above $M$. Indeed this holds at the
outer ends of the neighborhood by the limiting linear factor and
the positive value at $M$. No root can pass $M$ there. This
interval persists under~\eqref{eq:tilt}. For a singleton the retained
root instead passes its own knot at $c=R_i\nu_i$, with nonzero slope.

\subsection{Encounters at other knots}

For $i\notin S\ne\emptyset$, the roots of $S,S+i$ meet at $m=y_i$
at $c=R_i t_*$. The $m$-derivatives in~\eqref{eq:F} are nonzero
and different by Lemma~\ref{lem:choice}, while the $c$-derivatives
are both $(y_i-X)D_*\ne0$. Thus the graphs have distinct slopes.
This list is exhaustive because evaluating $F_S$ at a fixed knot
is affine in $c$, and including the knot in the sum adds zero there.
The order needed below is as follows.
\begin{itemize}
\item For $i>k$, both means $M$ are above $y_i$. Both encounters
use the moving roots before their respective intervals near $R_k$.
The other quadratic root, when present, is near $y_k$.
\item For $i<k$, both means are below $y_i$. The contact is after
the second intervals, whenever present. For $S+i$ this follows
from the side of $M$ just established in the same $R_i$ neighborhood.
For $S$ it is the larger moving root that arrives at $y_i$.
\end{itemize}

\lead{Separating events}
Before the tilt make a tiny general change of the $\nu_i$ inside
the strict conditions of Lemma~\ref{lem:choice}. The $c_{0,S}$
are distinct linear functions by their supports. At $R_i$ the
contacts use distinct supports omitting $i$, and the singleton's
own level uses only $i$. Two different discriminants there have
generically disjoint zero sets. Vary a multiplier belonging to
only one of them with all roots of the other fixed. At fixed $c$
the discriminant of $F_S$ depends quadratically on such a
multiplier $\nu_\ell$ with nonzero leading coefficient
$C^2 h_\ell^2(1-y_\ell)^2$. The same argument separates a
discriminant from an incidence level, since their supports differ.
An index only in the level moves it away from the fixed roots.
Avoid all these finitely many proper conditions, then take the
tilt small. Only the event parameters need disjoint neighborhoods.
Nonreal intervals of unrelated pairs may overlap.

\section{When a light evaluation vanishes}\label{sec:contact}

We have yet to resolve the meetings at $m=y_i$. At these points
solving the square equations by separately fixing signs would lose
the information needed to tell the two pictures below apart.

\begin{picturebox}
\includegraphics[width=\linewidth]{encounters.pdf}
\captionof{figure}{\textbf{Two outcomes of resolving a crossing.}
The dashed lines $A,B$ give the two limiting names. The drawings
use $z^2=t^2\mp a^2$ with $a>0$. On the right a path entering on
the upper branch exits with a different limiting name.}
\label{fig:contact}
\end{picturebox}

\begin{lemma}[Local sign]\label{lem:local}
At a contact of $S,S+i$ with $S\ne\emptyset$, the sign of
$D_* d_S d_{S+i}$ selects the outcome in Figure~\ref{fig:contact}.
A positive sign creates a single nonreal interval with two ordinary
folds. A negative sign preserves two real roots and exchanges the
limiting names. A singleton passing its own knot has a single
unramified continuation on the residual surface.
\end{lemma}

\begin{proof}
First take a meeting of two different nonempty groups. Retain
$z=u_i$ as a variable. Solve the other radicals and the sums, then
$Z_*,H$ by the same simple equations as in Section~\ref{sec:blocks}.
Keep the remaining special equation $f(m,z,c)=0$, suppressing the
small parameters. At zero scales and $b=0$ we may normalize it as
\[
  f=(m-X)k_* c m-CJm(1-m),\qquad
  \binom{k_*}{J}=
    \sum_{\ell\in S}h_\ell(m-y_\ell)\binom{1}{-\nu_\ell}
          +\frac{h_i(m-y_i-z)}{2}\binom{1}{-\nu_i}.
\]
The two substitutions $z=\pm(m-y_i)$ give $mF_S$ and $mF_{S+i}$
respectively. Hence at the meeting
\begin{align*}
 f_m+f_z&=y_i F'_S(y_i),& f_m-f_z&=y_i F'_{S+i}(y_i),\\
 f_c&=y_i(y_i-X)D_*,& Z_*&=(X-y_i)D_*/C .
\end{align*}
In particular $f_z\ne0$ and we can solve for $z=z(m,c)$, with
$z_c\ne0$. We still have to impose
\[
          W=T(y_i)^2-z^2-4\epsilon Z_*y_i(1-y_i)=0 .
\]
At the unperturbed point the two factors $T(y_i)\pm z$ meet
transversely in $(m,c)$ since $T(y_i)=m-y_i$ there. At $\epsilon=0$
their common zero persists under the small tilt and small $\gamma$.
At the initial crossing the derivatives satisfy
\begin{equation}\label{eq:critical}
 \tfrac12 W_{mm}=1-z_m^2
     =-\frac{y_i^2F'_S(y_i)F'_{S+i}(y_i)}{f_z^2},\qquad
 W_\epsilon=-4 Z_*y_i(1-y_i).
\end{equation}
These signs persist. Solve $W_m=0$ for the critical point and
multiply the resulting critical value by the sign of $W_{mm}$. At
$\epsilon=0$ this is a function of $c$ with a nondegenerate maximum
of zero, by the transverse product. Its derivative in $\epsilon$ at
the maximum has the sign of $D_* d_S d_{S+i}$ by~\eqref{eq:critical}.
A positive displacement gives two transverse zero crossings and a
nonreal interval. A negative one keeps both roots real and separated.
For the latter the two real roots preserve their order in $m$ while
the limiting names have opposite orders on the two sides. All these
conclusions hold for sufficiently small positive $\epsilon$ uniformly
for small $\gamma$, by strict curvature and the strict signs away
from the meeting.

\lead{The singleton's own knot}
Here all other light signs are linear. Use
$e=(T(y_i)-u_i)/2$ as the extra coordinate. This is a regular change,
since initially $T(y_i)=m-y_i$ is independent of $u_i$. At $e=0$
the eliminations determining the other radicals, $k_*,J,H,Z_*$
have the exact solution
\[
        k_*=J=H=Z_*=0,\qquad T(x)=m-x,\quad u_\ell=m-y_\ell .
\]
Consequently all four scalars and the remaining special equation
are divisible by $e$. Divide that equation and the square at $i$ by
$e$. The latter now reads
\[
                 T(y_i)-e=\epsilon(Z_*/e)y_i(1-y_i).
\]
At the initial parameters the divided special equation is, up to a
unit, $h_i m[c(m-X)+C\nu_i(1-m)]=0$, by direct substitution of
$k_*=h_i e$ and $J=-h_i\nu_i e$. Its $m$-derivative at
$(m,c)=(y_i,R_i\nu_i)$ is nonzero, and the other divided equation
reads $m-y_i-e=0$. These give one simple real continuation.

To justify the division, take fixed small positive scales near this
last event. The special directions have $r$ just below $1$ and
$d<0$, so all directions are distinct. On the square surface the
zero $e=0$ forces $L=0$ and the local signs on every other row
to be those of a linear column. Conversely that line has $e=0$.
At the line point with $u_i=0$ the variation of $u_i$ alone is
tangent to the surface and has nonzero $e$-derivative. Thus the
line is locally cut once, also nearby. Equivalently on the line
the ratio of the linear height to the abscissa varies, and away
from the zero evaluation the same conclusion follows by varying
$L$ in its square. Taking the ideal quotient by $e$ commutes with
the invertible local eliminations already performed. The last two
equations have this common factor and it is removed exactly once.
This is the residual intersection of Section~\ref{sec:surface}.
\end{proof}

In all contacts of two different groups a reversal at a nonzero
light evaluation remains, keeping the solutions off the line of
linear columns. The separate treatment of the singleton is essential
for this reason.

\section{Following the first forest}\label{sec:first}

Return to the real interval $0\le c\le c_+$ with~\eqref{eq:tilt}.
Use the labels at $c=0$ obtained from $b=c=0$ by the small change
to $b=-u$. This identification involves only simple real solutions.
For a nonempty set define the involution
\[
        \JJ(S)=\{k\}\cup(T_{k+1}\setminus S),\qquad
                k=\min S,\qquad T_{j+1}=\emptyset .
\]
It keeps the first index and toggles all later ones.

\begin{proposition}\label{prop:first}
For sufficiently small positive scales, the first part gives the
following joins. Each line counts one join per indicated index, with
two fold parameters per join.
\begin{center}
\begin{tabular}{@{}llr@{}}
\toprule
Index & Components joined & Count\\
\midrule
$S\ne\emptyset$ & $H_S$ with $U_S$ & $N$\\
$|S|\ge2$ & $V_S$ with the component of $H_{\JJ(S)}$ & $N-j$\\
$i<j$ & Components of $H_{\{i\}}$ and $H_{\{i+1\}}$ & $j-1$\\
\bottomrule
\end{tabular}
\end{center}
There are $4N-2$ real folds and no others on this part. Both
endpoints have all solutions real and simple. The labels $f_S$
are untouched.
\end{proposition}

\begin{proof}
The meetings near $C/X$ join $H_S$ with $U_S$, the stationary and
moving members of the group. Call this joined pair $L_S$.
The remaining member $V_S$, when present, is near the first knot of
$S$ and separate. The member of $L_S$ that remains near zero makes
no further contact.

Fix the first index $k$. Before reaching the neighborhood of $R_k$,
the moving members in this class encounter the levels
$R_j,R_{j-1},\ldots,R_{k+1}$. At level $R_i$ each one meets
exactly the group obtained by toggling membership of $i$. These
pairs are disjoint and the sign in Lemma~\ref{lem:local} is
negative. Thus the moving names are exchanged at each step.
Immediately before its second nonreal interval the moving member
of group $S$ carries a label in $L_{\JJ(S)}$. This interval joins
it to $V_S$. It precedes any contacts of $S$ at its first knot by
Section~\ref{sec:levels}. A singleton continues simply through
its own knot.

At $R_i$ with $i<j$, just one contact of two different groups has
positive sign. It is between $T_{i+1}$ and $T_i$. Both groups
have finished their second intervals if present. For $T_{i+1}$
this is the first earlier-index knot after its own neighborhood.
For $T_i$ its two possible members near $y_i$ have already joined.
The arriving components thus contain $L_{\JJ(T_{i+1})}$ and
$L_{\JJ(T_i)}$. Since $\JJ(T_r)=\{r\}$ the resulting join connects
the consecutive singletons. Other contacts at this knot are disjoint
pairs. Among these groups with first index at least $i$ the only
one that could be needed for a future selected contact is $T_i$
at $R_{i-1}$, and it has just taken part in the selected join.

For completeness, the lists exhaust the parameter interval. At
zero tilt the separated level calculation accounts for every
multiple root within each group, every shared vanishing light
evaluation and each regular passage through infinity. Different
groups with the same projected $m/h$ but distinct nonvanishing signs
are separated in the original variables. Use disjoint neighborhoods
of the event parameters. Off them all simple roots, including the
nonreal ones, persist by compactness. At them use the transverse
crossings and folds of Section~\ref{sec:levels} and the local
calculations of Lemma~\ref{lem:local}. The counts with multiplicity
exhaust $\D$. The limiting quadratic roots are all real outside
their listed intervals, including at the endpoints. Small tilt
followed by sufficiently small positive $\epsilon,\gamma$ preserves
all these conclusions.

The first joins are disjoint, the second attach one previously
separate vertex each and the last connect a chain without cycles.
The count of joins is $2N-1$.
\end{proof}

\section{The last part and its two scales}\label{sec:polygon}

Use the limit $r\to+\infty$, $d\to-\infty$ in~\eqref{eq:chart}.
Divide rows $A,D$, including their evaluations, by $r,-d$ respectively.
The directions become $(-1,-1/r)$ and $(1,1/d)$. At zero inverse
angles the bracket between them vanishes. The upper rows of both
special points are zero, so $Q\mu$ is regular there. In fact the
only terms with the vanishing denominator multiply zero entries.
Use this extension of the equations. We compute first with $\gamma=0$.

\subsection{Two separate branches at zero inverse angles}

Normalize the new $u_D=1$. The two special squares now give
$u_A=\pm1$ and prescribe the coefficient of $x^2$ in the quadratic
as one. Since $P=u_A$, $R=1$ in the limit, we have
$g=(u_A+1)/2$ and $h=g-1$. Thus $T(x)=t+(1-2ag)x$ and
$L=1-(1-2ag)^2$. These choices are simple in the normalized equations.

For $g=0$ the quadratic is $(t+x)^2$. A reversal set $K$ on the
full list of $j+1$ knots gives the equation
$\sum_{x\in K} b_x(t+x)=0$, with $b_X=1$, $b_{y_i}=\epsilon h_i$.
For $|K|\ge2$ take $t$ to be minus the weighted mean. No such mean
is a knot. For light sets this was arranged above, and for a set
containing $X$ and a light knot the mean lies strictly between $X$
and $y_1$ at small positive $\epsilon$. These $2N-j$ solutions are
simple by the nonzero evaluations and the nonzero total weight.
The empty set and a singleton give only linear columns. This part
does not move as $a$ changes.

For $g=1$, write $T_x=t+(1-2a)x$ and $e_x=(T_x-u_x)/2$ at a knot.
The equations become
\begin{equation}\label{eq:polygon}
  e_x(T_x-e_x)=a(1-a)x(1-x),\qquad
                e_X=\sigma a-\epsilon\sum_i h_i e_{y_i}.
\end{equation}
Call this the polygon branch, since the controls are the point
$(a,\sigma a)$ of the chain polygon. We decrease $a$ from $a_0$
to $\epsilon\lambda_-$, for a fixed small $\lambda_->0$ chosen
below. Here $\lambda_-$ refers to a ratio, unrelated to the direction
columns. We need $2N+1$ solutions of~\eqref{eq:polygon} counting
multiplicities.

\subsection{The large-ratio range}

Set $q_*=\epsilon/a$. At bounded $t$ substitute for $e_X$ and divide
its square equation by $a$. At $q_*=0$ this gives
\[
 t_0=(1-a)C/\sigma-(1-2a)X+a\sigma,\qquad
 t_0-a=(1-X-\sigma)((1-a)X/\sigma-a)>0 .
\]
The derivative in $t$ of the divided equation is $\sigma$.
The light squares at $t=a$ would be $(a-y_i)^2$ with $T_{y_i}>0$.
They are strictly positive at $t=t_0$. The heavy evaluation there
is $(1-a)C/\sigma-a\sigma>0$. This gives $N+1$ simple real labels
$f_S$ by their negative light signs. Section~\ref{sec:match} will
justify using these same names at both ends of the connecting interval.

The remaining solutions are large. Write
$T_*=q_*t$, $E_i=q_*e_{y_i}$ and $D_0=\sigma-\sum_i h_iE_i$.
Then~\eqref{eq:polygon} gives
\begin{align*}
 E_i\big(T_*+q_*(1-2a)y_i-E_i\big)&=q_*^2a(1-a)y_i(1-y_i),\\
 D_0\big(T_*+q_*[(1-2a)X-aD_0]\big)&=q_*(1-a)C.
\end{align*}
At $q_*=0$ choose $E_i=T_*$ on a nonempty set $S$ and zero
elsewhere. Then $T_*=\sigma/A_S>0$. The light derivatives are
$\pm T_*$ and the derivative of the last equation after elimination
is $-A_S T_*$. These simple real labels are denoted $p_S$. Both charts
work uniformly for $0\le a\le a_0$ and sufficiently small $q_*$ by
compactness. The extensions at zero are used for the limiting argument
only.

\subsection{The bounded-ratio range}

Use $\lambda_* = a/\epsilon$ and $m=-t$. Divide the heavy square
by $\epsilon$. At $\epsilon=0$ the light roots are $e_{y_i}=y_i-m$
for $i\in S$ and zero otherwise. Away from these knots the resulting
equation is
\begin{equation}\label{eq:small}
       Q_S(m)=A_S(m-M)(m-X)+\lambda_*[C-\sigma(X-m)]=0 .
\end{equation}
For the empty set keep only the second term. Its simple root
$X-C/\sigma<0$ gives $f_\emptyset$. At large fixed
$\lambda_*=\lambda_+$ the two roots for each nonempty $S$ have the
names $f_S,p_S$. Indeed as $\lambda_*\to\infty$ they have
$m\to X-C/\sigma$ and $m/\lambda_*\to-\sigma/A_S$, respectively.
These are the limits in the simple charts at $a=0$,
$q_*=1/\lambda_*$. The light signs agree. At the fixed overlap the
identifications persist for small positive $\epsilon$.

\section{Deleting the first index}\label{sec:radial}

\begin{proposition}\label{prop:second}
On the last part the labels $f_S,p_S$, for $S\ne\emptyset$, form
one tree for each last index. Each such pair joins, and each
nonsingleton group joins the group obtained by deleting its first
index. There are $2N-j$ joins and $4N-2j$ ordinary folds. The
remaining sheets stay simple and real. All sheets are real and
simple at both ends.
\end{proposition}

\begin{proof}
Write $A=A_S$. For nonempty $S$ the discriminant of~\eqref{eq:small}
in $m$ is
\[
                [A(X-M)+\lambda_*\sigma]^2-4A\lambda_* C.
\]
It has two simple positive zeros
\[
          \frac{A}{\sigma^2}
              \left(\sqrt C\pm\sqrt{C-\sigma(X-M)}\right)^2.
\]
Between them the two roots are nonreal. At the lower threshold
they meet inside $(M,X)$, since at small positive $\lambda_*$
both move into this interval and neither can return through its ends.
At the upper threshold they meet below zero, since both are negative
at large $\lambda_*$ and $Q_S(0)>0$.

\lead{Meetings at the light knots}
For $i\notin S\ne\emptyset$ a root can reach $y_i$ only at
\[
           \lambda_{i,S}=
               \frac{A(y_i-M)(X-y_i)}{C-\sigma(X-y_i)} .
\]
This is positive precisely for $i<\min S$. It is shared with $S+i$
since the new term vanishes there. Conversely at a knot in the
support remove it to recover this calculation. The empty set never
meets a knot at positive parameter. A singleton cannot encounter its
own knot.

The derivatives of both quadratics in $m$ at this meeting are negative.
For the first one
\[
        -\frac{Q'_S(y_i)}{A}=
        \frac{C(X+M-2y_i)-\sigma(X-y_i)^2}{C-\sigma(X-y_i)}>0
\]
since $y_i\le X/3$ and $\sigma<(1-X)/4$. The derivative of $Q_{S+i}$
is smaller by $h_i(X-y_i)$. Thus the meeting is on the smaller
root, below the lower threshold of both groups. This also excludes a
double root at a light knot.

Keep $z=u_i$ and eliminate the other light roots. In the divided
heavy square use $e_{y_i}=(T_{y_i}-z)/2$. At $\epsilon=0$ the
resulting $f(m,z,\lambda_*)$ restricts to the two quadratics on
$z=\pm(y_i-m)$. Their distinct derivatives give $f_z\ne0$, and
$f_{\lambda_*}=C-\sigma(X-y_i)>0$. Solve for $z$. The remaining
equation and its derivatives at the meeting are
\begin{align*}
 W&=T_{y_i}^2-z^2-4\epsilon\lambda_*(1-\epsilon\lambda_*)y_i(1-y_i)=0,\\
 \tfrac12 W_{mm}&=-Q'_S Q'_{S+i}/f_z^2<0,\qquad
                      W_\epsilon=-4\lambda_* y_i(1-y_i)<0 .
\end{align*}
The two factors at $\epsilon=0$ cross transversely since
$z_{\lambda_*}\ne0$. The local maximum in $m$ has a nondegenerate
minimum of value zero as $\lambda_*$ varies. It decreases under
positive $\epsilon$. Every such contact therefore opens a nonreal
interval between two transverse ordinary folds.

\lead{Separations and compactness}
Small changes of $h_i$ and $\sigma$ preserving the earlier strict
tests suffice to separate the finitely many levels. The incidences
are linear functions of the weights with positive coefficients on
their supports. At equal support their coefficients increase strictly
with $y_i$, since for $\ell\in S$ the derivative of
$(y_i-y_\ell)(X-y_i)/(C-\sigma(X-y_i))$ has the sign of
$C(X+y_\ell-2y_i)-\sigma(X-y_i)^2>0$. Two discriminants with
different supports can be separated by a weight belonging to only
one of them. Its quadratic coefficient at fixed $\lambda_*$ is
$(X-y_\ell)^2>0$. The same variation separates an incidence from
an unrelated discriminant, varying the incidence instead if needed.
The equal-support case was handled by the derivative test.

Choose $\lambda_->0$ below every level and $\lambda_+$ larger than
all of them and large enough for the previous overlap. Away from
disjoint small event neighborhoods the simple roots persist on this
compact interval. Different sign sets can coincide in their full
coordinates only when the mismatched light evaluations vanish,
which is precisely the list just resolved. There are $2N+1$ sheets
with multiplicity on this branch. Together with the $2N-j$ on the
other branch this exhausts $\D$. At fixed small positive $\epsilon$
the whole calculation, including the two end scales, persists for
sufficiently small $\gamma$ and small inverse angles. This order of
choices allows even a very small nonzero evaluation on the separate
branch.

\lead{Which labels join}
Run $\lambda_*$ downwards. Each $S$ has its own nonreal interval
before any encounter with another group involving $S$, giving the
join $f_S,p_S$. At every later contact one can choose the two
detours so that both names resume their limiting groups. Either
identification on the far side of a nonreal interval is possible
by changing one bypass. Other folds inside that interval involve
disjoint labels. A different choice therefore only changes
representatives within an already joined component.

After contracting the $N$ pairs, the remaining $N-j$ edges delete
the least index of each nonsingleton. They preserve the greatest
index and give a unique descending path to that singleton. This
proves the tree and fold counts.
\end{proof}

\section{Matching the two bases without a fold}\label{sec:match}

So far the forests are named at different ends of the connecting
interval. A wrong identification could turn an essential join into a
redundant one. We establish the matching before passing from limiting
coordinates to a single straight segment.

Fix $a=a_0$, $w=\sigma a$. For the tilt~\eqref{eq:tilt} take
\[
          u<\min_S\alpha_S,\qquad
          \kappa=\frac{a v}{1-a},\qquad 0<\kappa<\frac{a}{1-a}.
\]
In the next proposition $s$ runs from zero to infinity, with
$r,d$ as in~\eqref{eq:line}. The endpoint means the normalized
chart of Section~\ref{sec:polygon}.

\begin{proposition}\label{prop:match}
At fixed sufficiently small $\epsilon>0$, then sufficiently small
$\gamma>0$, all sheets on this connecting interval are simple and
real. The finite labels match $f_S$ with $f_S$, including the ordered
one. For every nonempty $S$, the sheet $H_S$ reaches $p_S$. The
remaining $U_S,V_S$ exhaust the separate branch at the last end.
\end{proposition}

\begin{proof}
We give separate estimates near the simultaneous special directions
and away from them. A small fixed $s_0>0$ will lie in both calculations.

\subsection*{When both parameters are small}

Put
\begin{align*}
 \rho&=s+\gamma,\qquad \theta=\gamma/\rho,\\
 b_*&=-\theta u-(1-a)\kappa(1-\theta),\qquad c_*=-a(1-\theta).
\end{align*}
Then $r=1-\rho c_*/a$ and $d=\rho b_* /(1-a)$. In the scale
$g=1$ the limiting equations at $\epsilon=\rho=0$ are unchanged
uniformly on $0\le\theta\le1$. The finite solutions stay real
and simple. For the others set $g=\rho\epsilon H$,
$L=4\epsilon Z_*$. Equations~\eqref{eq:divided} apply with
$(\gamma,b,c)$ replaced by $(\rho,b_*,c_*)$ and each deformation
term $J$ replaced by $\theta J$, since only this term still carries
$\gamma=\rho\theta$. The limiting equation at $h=1$ is
\begin{equation}\label{eq:corner}
 (m-M)(m-X)[b_*(1-m)+c_*m]
                    +\theta\alpha_S(m-M')m(1-m)=0 .
\end{equation}
Again remove $m-y_i$ for a singleton.

For $0<\theta<1$ the leading coefficient of the full cubic is
$(1-\theta)((1-a)\kappa-a)+\theta(u-\alpha_S)<0$.
The values at $0,X,1$ have signs $-,+,-$. For a nonsingleton the
values at $M',M$ have signs $-,+$. Consequently the three roots
are in
\[
                (-\infty,0),\qquad(M',M),\qquad(X,1).
\]
For a singleton omit the middle root. At $\theta=1$ the last root
is $1$ and the others remain separate. At $\theta=0$ the roots are
\[
       -\frac{(1-a)\kappa}{a-(1-a)\kappa},\qquad
                M\ \text{for a nonsingleton},\qquad X .
\]
They are simple and avoid every light knot. The root at $X$
is harmless because the heavy evaluation was eliminated by a
linear equation. Returning $u$ to zero at $\theta=1$ identifies the
negative root with $H_S$, the root at one with $U_S$ and the middle
one with $V_S$. Uniformity of the simple charts on the compact
$\theta$-interval gives the claim up to some fixed small $s_0>0$
for sufficiently small positive $\epsilon,\gamma$. It includes
$\gamma=0$ at $s=s_0$.

\subsection*{Away from the corner}

On $0\le1/s\le1/s_0$ first put $\gamma=0$. Use $p=r-a$, $q=a-d$, $B=a(1-a)$ as before.
Equations~\eqref{eq:special} and the special squares become
\begin{equation}\label{eq:angles}
 (1-r)(L-4Bg^2)=4(1-a)g(m-hr),\qquad
 d(L-4Bg^2)=4ag(m-hd).
\end{equation}
When $g=1$ put $L=4B(1-\xi)$. Write $\zeta=q/(p+q)$. Solving gives
$m=\ell(0)\xi$, $h=(\zeta-a)\xi$, where
\begin{align}
 \ell(x)&=\frac{pq}{p+q}-B+(a-\zeta)(x-a)\notag\\
      &=\frac{s[a x+(1-a)\kappa(1-x)+\kappa s]}{1+(1+\kappa)s}>0
                           \quad(0\le x\le1).\label{eq:ell}
\end{align}
Take $\omega=1/\ell(X)$, $D_x=\ell(x)/\ell(X)$ and
$z=\ell(X)\xi$. These coefficients extend to $1/s=0$ with
$\omega=0$, $D_x=1$. Write $s_x=a+(1-2a)x$ and $C_x=x(1-x)$.
The knot equations are
\begin{equation}\label{eq:along}
 \begin{aligned}
   T_x&=s_x+D_x z,\qquad u_x^2=T_x^2-4B(1-\omega z)C_x,\\
   T_X-u_X&+\epsilon\sum_i h_i(T_{y_i}-u_i)=2w .
 \end{aligned}
\end{equation}

\lead{The finite chart}
Eliminate $u_X$ by the last equation. At $\epsilon=0$ the
heavy square is linear with nonzero slope in $z$. Its solution is
\[
      z=\frac{(a(1-X)-w)((1-a)X-w)}{w+BC\omega}>0,\qquad
                         0\le\omega z<1 .
\]
The heavy evaluation $T_X-2w$ is positive. Since
$T_x>s_x\ge2\sqrt{BC_x}$, all light signs give simple real
solutions. At $s_0$ these are precisely the finite ones of the first
calculation by the shared finite equation, bounded coordinates and
matching signs. At infinity $t=a+z$ has limiting value
$(1-a)C/\sigma-(1-2a)X+a\sigma$ as $\epsilon\to0$. Thus the
labels are $f_S$ with their original signs.

\lead{The large chart}
Set $z=W/\epsilon$ with $W>0$. Use the positive heavy square root
and negative light signs just on $S\ne\emptyset$. The quantities
$\epsilon u_x$ are analytic near the nonzero limits $\pm D_xW$.
In the heavy contribution use
\[
            T_X-u_X=\frac{4B(\epsilon-\omega W)C}
                                   {\epsilon T_X+\epsilon u_X}.
\]
The last equation of~\eqref{eq:along} at $\epsilon=0$ is therefore
\[
                  -2BC\omega+2W\sum_{i\in S}h_i D_{y_i}=2w ,
\]
with one positive simple root uniformly on the compact range.
At fixed $s_0$, $h=(\zeta-a)\xi$ diverges in magnitude and
\[
         \frac{m}{h}
         =\frac{(1-a)\kappa+\kappa s_0}{(1-a)\kappa-a}<0.
\]
After normalizing $h=1$ the light signs relative to $T$ are reversed
precisely on $S$. Both $g/h$ and $L/h^2$ in the original scale
are $O(\epsilon)$. Thus these roots lie in the small-$g$ chart.
The displayed ratio tends to the negative root at $\theta=0$
in~\eqref{eq:corner} as $s_0\to0$. Only $H_S$ has that sign set
and negative ratio there. At infinity $W$ tends to $w/A_S$
as $\epsilon\to0$, so $(\epsilon/a)t\to\sigma/A_S$. These are
exactly the labels $p_S$.

\lead{Zero chain sum}
At $g=0$ equations~\eqref{eq:angles} force $L=0$. Normalize
$h=1$ and take $T(x)=m-x$. Reversing a nonsingleton of the full
knot list forces $m$ equal to its weighted mean by~\eqref{eq:linear}.
The mean avoids all knots for fixed small positive $\epsilon$.
The sum equation has nonzero derivative in $m$, and the two rows
of~\eqref{eq:angles}, with their right sides subtracted, have
Jacobian determinant in $L,g$ equal to
$4(p+q)\ell(m)$, hence nonzero. This supplies the other
$2N-j$ sheets for each finite $s\ge s_0$.

\subsection*{At infinity and back to positive deformation}

In the $g=1$ chart the special evaluations before dividing the rows
by $r,-d$ are
\[
                  p+(B-ap)\xi,\qquad q+(B-(1-a)q)\xi .
\]
Both divided evaluations tend to one at fixed positive $\epsilon$,
since $\xi=\omega z\to0$. The chain has
$T(x)=a+z+(1-2a)x$ there, the polygon normalization. The zero-sum
solutions have divided special evaluations tending to $1,-1$.
Negating the whole column gives the other normalization of
Section~\ref{sec:polygon}. Both charts there are simple at $a=a_0$.

At fixed sufficiently small $\epsilon$ we now have a compact set
of distinct simple real sheets on $0\le1/s\le1/s_0$. Taking
$\gamma>0$ sufficiently small preserves them and the identifications
at $s_0$. It also preserves the calculations on the last part.
Near $s=0$ the first argument is uniform. This completes the
matching.
\end{proof}

\section{The single straight segment}\label{sec:line}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
Here is the order of choices, all at fixed $n$.
\begin{enumerate}
\item Fix the knots, a sufficiently small $\tau$ in
Lemma~\ref{lem:choice}, and the multipliers. Choose the weights and
multipliers in a small open neighborhood of these values, and
$0<\sigma<(1-X)/4$, separating the finite sets of levels of
Sections~\ref{sec:levels} and~\ref{sec:radial}. Keep $c_+>R_1$ fixed.
Choose the two bounds $\lambda_\pm$ of the polygon calculation.
\item Choose $u,v$ for~\eqref{eq:tilt} small enough for both the
first part and the matching, and put $\kappa=a_0v/(1-a_0)$.
Choose the overlap $s_0$ as in Section~\ref{sec:match}. Take
$\epsilon>0$ sufficiently small, then $\gamma>0$ sufficiently small.
These choices cover the finitely many compact calculations and the
strict target margins below.
\item Use~\eqref{eq:line} with one small $\delta>0$ on
\begin{equation}\label{eq:interval}
        -\gamma c_+/a_0\ \le\ s\ \le\
                           (a_0-\epsilon\lambda_-)/\delta .
\end{equation}
Finally perturb the first column as in Lemma~\ref{lem:flag}
and then make arbitrarily small general changes to the strict flag
and affine segment.
\end{enumerate}

\lead{From three calculations to one interval}
At $\delta=0$ the range $-\gamma c_+/a_0\le s\le0$ agrees exactly
with the first calculation in reverse, because
$c=-a_0s/\gamma$ and $b=-u+vc$. From $s=0$ to infinity with
$a=a_0$ the solutions are simple and real by
Proposition~\ref{prop:match}. At zero inverse angles we then
decrease $a$ along the last part of the construction.

For fixed $\epsilon,\gamma$, use coordinates $z=1/s,a$ near
$(0,a_0)$. The inverse angles
\[
      1/r=\frac{z}{1+z},\qquad
      -1/d=\frac{z}{\kappa+z\gamma u/(1-a_0)}
\]
are regular there. All sheets are simple at the corner, so there is
a rectangle $0\le z\le z_0$, $a_0-\Delta\le a\le a_0$ where each
sheet lies in its own neighborhood and there is no branching.
Take $a_0-\Delta>\epsilon\lambda_-$.

On the compact segment through $s=1/z_0$,~\eqref{eq:line} converges
with its first derivative in $s$ to the first two calculations as
$\delta\downarrow0$. On $\epsilon\lambda_-\le a\le a_0-\Delta$
it converges with its first derivative in $a$ to the last one,
since $z=\delta/(a_0-a)$. Between them the path
$z(a_0-a)=\delta$ remains in the rectangle if $0<\delta<z_0\Delta$.
It gives exactly the same identification of all labels. Thus one
sufficiently small finite choice of $\delta$ preserves every listed
simple continuation and transverse fold. All parameter changes here
are regular on their respective finite ranges. In particular
$\dd\eta/\dd s=-(1+\kappa)\eta^2$ never vanishes on the actual
segment.

\lead{Strict interior}
For $s<0$ we have $r$ near one, $d<0$ by the tilt, and $a$ near
$a_0$. For $s\ge0$ we have $r\ge1$, $d<0$ and
$a\ge\epsilon\lambda_->0$. Thus $p=r-a,q=a-d$ have a strict margin
at fixed $\epsilon$. The point $(a,\sigma a)$ is interior even to
the triangle under $K(x,X)$ over this whole compact range of $a$,
including a small extension past $a_0$. With $\epsilon>0$ fixed
the undeformed chain polygon contains that triangle. Take $\gamma$
small enough for the deformed polygon and the $O(\gamma)$ errors in
the two remaining masses in Section~\ref{sec:parameters}. This gives
a positive representation of the target throughout~\eqref{eq:interval}.
For fixed $\delta$ the segment is compact. Full rank and a finite
cover of the segment preserve strict representations for all the
remaining perturbations.

\lead{Passage to the actual disks}
The indicated simple points and ordinary folds persist under those
perturbations by local elimination and transversality. At the
singleton line contacts use the residual equations of
Lemma~\ref{lem:local}. At the zero inverse angles we used the
normalized chart only to reach positive finite parameters.
On overlapping charts the same labeled roots have been identified.
Their count with multiplicity equals the general degree
\eqref{eq:count}. For general final data each simple piece therefore
represents the continuation of actual disks. There can be no further
branching of these disks on the interval. An isolated failure of a
marked coordinate can be avoided by a small detour at a regular
point of the continued cover. General endpoints lie in the ordinary
marked chart. The finite cover of the compact interval by simple and
fold neighborhoods shows that the conclusions persist in an open
neighborhood of such data.

\lead{The count}
Base the continuations near the common all-real position $s=0$.
The first part gives $2N-1$ joins, the last $2N-j$ and the
connecting interval none. Identify $H_S$ with $p_S$ and use the
matching of $f_S$ from Proposition~\ref{prop:match}. The last
forest connects every group to its last singleton, and the first
connects consecutive singletons and attaches every $U_S,V_S$.
Thus all $4N-j=\D-1$ nonordered labels are connected. Each join
uses two real folds, giving
\[
                     (4N-2)+(4N-2j)=2(\D-2).
\]
The meridians can be taken in an arbitrarily small complex tube.
Their transpositions generate the full symmetric group on this
connected graph. The ordered disk is simple along the whole compact
segment by Lemma~\ref{lem:order} and extends as one analytic branch
on a small neighborhood. It is fixed. This proves the theorem.
\end{proof}

\section{A sphere for the moving disks}\label{sec:sphere}

The number $2(\D-2)$ is the branch count of a degree-$(\D-1)$
rational function with simple critical points. This observation has
a geometric explanation. The identification below is over the
\emph{same} parameter, with no analytic change of target coordinate.

\begin{theorem}[Completion of the interval]\label{thm:sphere}
Suppose a connected component of a real analytic cover in a thin
tube of a closed interval has degree $d$, only separate ordinary real
folds and all points real at both endpoints. If there are $2E$ folds,
the component has a unique compact extension over the projective
parameter line without additional branch values, up to isomorphism
over that line. Its genus is $E-d+1$. At the minimum $E=d-1$
this extension is a real rational function of degree $d$, unique
up to a real projective change of source coordinate.
\end{theorem}

\begin{proof}
Label the sheets on the upper half of the tube from the left
endpoint. Label on the lower half by reflection, with the same
initial names. On every regular real subinterval the gluing from
an upper label to the lower label of the same point is precisely
the conjugation involution. Its transpositions pair up the nonreal
sheets. As in the lower bound, each such pair persists over an
interval between two folds. Call this interval a slit. Slits involving
a common label are disjoint, even at their ends. Slits involving
disjoint labels can overlap in the parameter.

Take $d$ copies of the parameter sphere. Cut the two copies involved
in each slit along it and glue the upper bank of each to the lower
bank of the other by the identity on the parameter. At the tips use
the square-root coordinates. This gives a compact Riemann surface
with real structure from reflection. The matching on all real
subintervals agrees with the original one on the tube, hence the
identification over the two half-tubes extends over the real locus,
including the folds. In particular the surface is connected.

Shrink the tube to a closed topological disk with regular boundary.
Every extension unbranched on the exterior disk has to use $d$
separate disks there, each mapping by degree one. The identifications
extend uniquely over them by the base coordinate. Riemann--Hurwitz
gives $2g-2=-2d+2E$. A real curve of genus zero with a real point
is a projective line over $\R$, proving the last assertion.
\end{proof}

This extension discards whatever branching the original equations
had outside the tube. For related classification and reality
questions about rational functions see \cite{NSV,EG}.

\subsection{A cubic for the hexagon}

For the two positive turns $0<\alpha<\beta<1$ of
Section~\ref{sec:six}, take
\[
 R(z)=Az\left(1+\frac{b}{z^2-1}\right),\qquad
 w_\pm=1+\frac{b\pm\sqrt{b(b+8)}}{2},\qquad
 h(w)=\frac{2w^{3/2}}{1+w}.
\]
For $0<b<1$ and $A>0$ the critical points are
$\pm\sqrt{w_-},\pm\sqrt{w_+}$, with values
$\pm A h(w_-),\pm A h(w_+)$. Indeed
$R'/A=1-b(z^2+1)/(z^2-1)^2$. As $b$ increases from zero to one,
$w_-$ decreases from one to zero and $w_+$ increases from one to
three. Thus there is a unique $b$ with
$h(w_-)/h(w_+)=\alpha/\beta$. Put $A=\beta/h(w_+)$.
In our example $0.05218<b<0.05219$ and $0.5516<A<0.5517$.

\begin{picturebox}
\includegraphics[width=\linewidth]{sphere.pdf}
\captionof{figure}{\textbf{The same tube on a new sphere.}
The left side uses the names at the center of Figure~\ref{fig:quartic}.
The right side plots $R(z)=u$ with the target $u$ horizontal.
The dashed levels are the finite poles $z=\pm1$.}
\label{fig:sphere}
\end{picturebox}

At target zero the inverse images in order are
$-\sqrt{1-b},0,\sqrt{1-b}$. Their derivative signs are $-,+,-$.
The latter two meet at the positive inner critical value, as seen
from the increase and then decrease between zero and the positive
pole. They return at the next value. Reflection gives the other
pair. Identify the three central inverse images in order with
$L,\infty,-L$. The slit data agree. This cubic therefore models
the three moving disks over the tube, although their original
continuation reaches all four members of a genus-six cover.

\subsection{The signs of real inverse images}

For a tree, color each upper sheet by the hemisphere in which it
lies relative to the real circle of the completed source. This is
well defined since a real point cannot map to a nonreal value.
At a slit the upper sheet of one label meets the reflected lower
sheet of the other at a nonreal point. Their colors must be opposite.
At a totally real regular fiber the two colors give the signs of
the local maps on the real circles, up to simultaneous reversal.
Hence the absolute real topological degree is the absolute difference
of the two color counts.

\begin{proposition}\label{prop:colors}
The rational function of degree $\D-1$ from the family constructed
in Theorem~\ref{thm:main} has absolute real degree one for even
$n$ and zero for odd $n$.
\end{proposition}

\begin{proof}
Use the same half-plane for every bypass. We now need the actual
labels on each slit, whereas the earlier component arguments allowed
arbitrary representatives. In the scalar charts above a pair of
real roots reverses order after bypassing both ends $a,b$ of its
nonreal interval in the same half-plane. Its squared difference is
$(t-a)(t-b)$ times a positive real analytic unit on a neighborhood
of the closed interval. Continuing the square root through the same
half-plane at both factors reverses its real sign. This holds also
when reading the first part in reverse. For a small gap opening from
a transverse crossing the limiting names therefore follow their own
graphs. An avoided meeting still interchanges those names.

For the internal intervals of the quadratics the scalar roots are
simple throughout the open nonreal interval and the leading
coefficients stay nonzero, so the same order test applies. For the
first forest the internal intervals lie near $R_k$ above $\alpha_S$.
For the last forest the coefficient is $A_S>0$. All these comparisons
can be made on the separated limiting charts and retained on fixed
bypass paths under the final perturbations.

The actual edges in the common labeling are
\begin{equation}\label{eq:tree}
 \begin{array}{ll}
       H_S\text{---}U_S,\quad H_S\text{---}f_S & S\ne\emptyset,\\
       U_{\JJ(S)}\text{---}V_S,\quad
       f_{S\setminus\{\min S\}}\text{---}f_S & |S|\ge2,\\
       U_{\{i\}}\text{---}U_{\{i+1\}} & i<j .
 \end{array}
\end{equation}
Indeed the gap near zero leaves $U_S$ moving, and the avoided
meetings toggle the tail as in Proposition~\ref{prop:first}.
The moving label $U_{\JJ(S)}$ is the smaller root before the
internal interval near $R_k$, since at the incoming end of its
neighborhood that limiting root is below $y_k$ by a fixed margin
while the other tends to $y_k$. It exits as the larger root.
The selected meeting of $T_{i+1},T_i$ takes this larger member for
$T_i$, because $F'_{T_i}(y_i)>0$ by Lemma~\ref{lem:choice}.
It takes the moving member of $T_{i+1}$ as well. These selected
meetings preserve names across both ends. The disjointness argument
of Proposition~\ref{prop:first} thus gives the specific consecutive
$U$ labels. In the last forest $p_S=H_S$ enters as the smaller
$m$-root at large ratio and exits larger. All later meetings use the
smaller roots and preserve names. They therefore use the $f$ labels
of~\eqref{eq:tree}.

Give $U_{\{1\}}$ color $+1$. The edge list forces
\[
 \chi(U_S)=\chi(f_S)=-\chi(H_S)=(-1)^{|S|+\max S-2},\qquad
                   \chi(V_S)=-\chi(U_{\JJ(S)}).
\]
The sum over $f_S$ with $S\ne\emptyset$ is one, by cancellation
among the subsets with any given last index greater than one.
The $U_S,H_S$ cancel. Since $\JJ$ is involutive and sends
$\{i\}$ to $T_i$, the remaining total is
\[
         1-\sum_{|S|\ge2}\chi(U_{\JJ(S)})
            =\sum_{i=1}^j\chi(U_{T_i})=\sum_{i=1}^j(-1)^{i-1}.
\]
Now $j=n-5$, proving the formula.
\end{proof}

For the seven rows of Section~\ref{sec:seven} the tree in
Figure~\ref{fig:seven} also has five labels of each color.

\section{What can be selected?}\label{sec:selection}

The sharp segment gives a short test for choosing some of the disks.
Take one rational function on the cover that the disks form over the
parameter line, and let $T_i$ be its values on the $\D$ sheets.
Continuation along the line permutes these terms just as it permutes
the disks. Suppose the nonordered terms are pairwise distinct
as germs, and that the ordered term and total $\Omega$ are analytic
on the real segment. This includes the signed terms of \cite{Share}
on a general member of our open family, where the sum of all terms is
the canonical form.

\begin{corollary}\label{cor:selection}
Any complex-valued $C^\infty$ function on the real interval that
agrees on a dense regular open set with a possibly changing subset sum
belongs to the list
\[
                   0,\qquad \To,\qquad \Omega-\To,\qquad\Omega .
\]
For a fixed segment and fixed terms, some finite order of
differentiability suffices.
\end{corollary}

\begin{proof}
Continuity extends the property to all regular points. Outside
finitely many parameters the function must follow one analytic
choice, since different algebraic germs can agree at only finitely
many regular positions unless identical. At an exceptional position
the two sides have convergent Puiseux series. Smoothness excludes
poles and nonintegral powers, and matches all Taylor coefficients.
Thus the function extends holomorphically to a neighborhood of the
segment by compactness. Each transposition of two nonordered labels
$i,j$ there must preserve the germ. If $a_i$ are its chosen indicators
at the base, subtraction gives $(a_i-a_j)(T_i-T_j)=0$. Theorem
\ref{thm:main} forces all these indicators equal. Each listed
expression is available and analytic by assumption.

Only finitely many pairs of one-sided branches can meet at the
exceptional positions. If two of them do not fit together smoothly,
this shows at some finite order. The largest of these orders
suffices for this segment and these terms.
\end{proof}

\lead{The whole line}
The ordered term is analytic along the segment. On the whole complex
line it mixes with all the others.

\begin{proposition}\label{prop:whole}
For a general member of the open family in Theorem~\ref{thm:main},
continuation along the whole complex parameter line gives the full
symmetric group $S_{\D}$. A rational function of the parameter that
agrees with a subset sum on an interval is $0$ or $\Omega$. A sum
of $j$ of the $\D$ terms has exactly $\binom{\D}{j}$ branches.
\end{proposition}

\begin{proof}
Fix the flag and let the target move in $\C^4$. While its first two
coordinates $y_1,y_2$ stay fixed, so does $\lambda$. Write $z_3,z_4$
for the last two columns of $z$. Then $\mu^\T Qu=0$ gives the other
two coordinates from the completed column,
\[
 y_3=\frac{z_3^\T Qu}{f^\T Qu},\qquad y_4=\frac{z_4^\T Qu}{f^\T Qu}.
\]
So the disks over this plane form an open part of the irreducible
surface $X$ of Section~\ref{sec:surface}, and their group is
transitive. Hence the disks over a dense open set of targets in $\C^4$
form an irreducible variety. By Bertini's theorem its part over a
general line is irreducible too \cite[Th\'eor\`eme~6.3(4)]{Jou}. The
exceptional lines lie in a proper algebraic set, which contains no
open set of real lines. Along a general segment of our family the
group is therefore transitive. It contains $S_{\D-1}$ by
Theorem~\ref{thm:main}, so it is $S_{\D}$.

The subtraction in the last proof now applies to all pairs of labels.
It shows that a rational subset sum has equal indicators. Suppose the
sums over two sets of $j$ labels agree. The differences $a_i$ of their
indicators satisfy $\sum_i a_iT_i=0$, and the same subtraction makes
them all equal. Their sum is zero, so the sets agree. The group
therefore carries a sum of $j$ terms to $\binom{\D}{j}$ different ones.
\end{proof}

\lead{Scope of the test}
The signed term is a scalar coefficient in a specified coordinate
normalization. We evaluate that coefficient on a line. The pullback
of a four-form to a line would vanish. To see that the germs are
distinct, fix $\lambda,\mu$ and vary $f$. By \cite[eq.~(5)]{Share}
the term of a disk is a nonzero factor independent of $f$ times
$(f^\T Qu_i)^4$, with $u_i$ here denoting its completed column.
Distinct disks have distinct $[Qu_i]$ at a general section. Indeed if
two columns agree modulo linear columns after rescaling, subtraction
of their square equations gives a conic relation linear in height,
excluded at a general section in Section~\ref{sec:surface}. Varying
$f$ separates the fourth powers. These are open requirements at a
general point of a general segment.

The rational completion supplies a surface on which one can follow
a moving label above the tube. There is no claim that an unsummed
coefficient continues meromorphically across the rest of that
sphere. The signs in Proposition~\ref{prop:colors} refer to the
real map. They do not prescribe a phase or an integration cycle.

\pdfbookmark[1]{Checking the calculation}{paper.checks}
\section*{Checking the calculation}
For a first check, start at the six-row matrix. The first script
below expands the conic determinant, tests all endpoint minors
and counts the four turns. The second does the same for seven rows
and eighteen turns, and follows the eleven disks with error bounds.
The last group also checks rational bounds on the parameters of the
cubic for the hexagon. The other scripts follow the proof of the
general construction.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Directory under \data{checks/}& Calculation\\
\midrule
\data{six} & The six-row determinant and its binary discriminant\\
\data{seven} & The seven-row polynomial, its eighteen folds and nine pairs\\
\data{blocks} & The divided equations and retained factors\\
\data{choice} & The multiplier thresholds and derivative signs\\
\data{contacts} & The two outcomes at a crossing and the first forest\\
\data{polygon} & The small end of the polygon and the second forest\\
\data{segment} & Affineness in $\eta$ and matching at the corner\\
\data{slits} & The hexagon cubic and the actual tree through 13 rows\\
\bottomrule
\end{tabular}
\end{center}
Each group has a plain text transcript and a fresh-copy replay. Run
\data{python3 -B build.py -{}-checks-only} from the accompanying
source directory. Propositions for six and seven rows use their
calculations as steps of the proof. The results for arbitrarily many
labels and sufficiently small scales use the written proofs.

\begingroup\small
\pdfbookmark[1]{References}{paper.references}

\endgroup

\section*{A note on process}
{\small\noindent
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text, software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits, each system checking work produced by the other. The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the results worth a referee's time, are the author's. The results are offered as proof candidates pending external review. No priority claim is made.\par}

\vfill
\noindent\begin{minipage}{\linewidth}
\footnotesize\color{dim}\textcopyright\ 2027 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
The accompanying original code is licensed under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.\end{minipage}

\end{document}